\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[shortlabels]{enumitem}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154971}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={The Borel spectrum of isomorphism for complete first-order theories},pdfauthor={Xuyang Peng}}
\setlist{leftmargin=*,topsep=5pt,itemsep=3pt}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newcommand{\Mod}{\operatorname{Mod}_{\omega}}
\newcommand{\Str}{\operatorname{Str}_{\omega}}
\newcommand{\Iso}{\mathsf{Iso}}
\newcommand{\cB}{\simeq_{\mathrm{cB}}}
\newcommand{\Bor}{\simeq_{\mathrm{Bor}}}
\newcommand{\Loo}{L_{\omega_1,\omega}}
\newcommand{\om}{\omega}
\newcommand{\NN}{\mathbb N}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newcommand{\dd}{\mathord{\downarrow}}
\newcommand{\idw}{\mathrm{Id}_{\omega}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\cat}{\mathbin{{}^\frown}}
\newcommand{\CF}{\cite{CFHT}}
\newcommand{\AF}{\cite{AFK}}
\newcommand{\cl}{\operatorname{cl}}
\title{The Borel spectrum of isomorphism\\for complete first-order theories}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine which Borel degrees of isomorphism on invariant Borel classes of structures on $\omega$ occur on the full model spaces of complete first-order theories. Among nonempty classes the only exception is the degree with exactly two isomorphism types. The reductions in both directions can be chosen to induce inverse bijections on isomorphism types. The completions of one decidable theory of simple graphs suffice. Each completion is small, every homomorphism between models is elementary, and for computable infinitary inputs the realizing completions can be chosen decidable. In particular, isomorphism for a decidable complete theory of graphs is Borel bireducible with eventual equality of binary sequences. We also characterize when the maps can be replaced by a Borel bijection of the spaces of presentations. The proof encodes infinitary truth on separate records, applies the finite-diagram construction of Conant, Freitag, Harrison-Trainor and Terry, and uses the graph coding of Ackerman, Freer and Knight.
\end{abstract}

\section{Introduction}

Hjorth and Kechris asked which Borel equivalence relations can occur, up to Borel bireducibility, as isomorphism of countable models of a first-order theory. In particular, can one obtain every countable Borel equivalence relation? Marker \cite{Marker} records these questions and a sharp constraint on a possible example of essentially countable, nonsmooth isomorphism. The theory must be small. Gao \cite[Problem~11.1]{Problems} asks whether the isomorphism degree of a complete theory can lie strictly between equality of reals and equality of countable sets of reals.

We compare the full spectra for infinitary sentences and complete first-order theories. All languages are countable. We write $\Mod(\sigma)$ for the models of $\sigma$ with universe $\om$, and $\Iso(\sigma)$ for isomorphism on this standard Borel space. We use the same notation for a theory. By the L\'opez--Escobar theorem the classes $\Mod(\sigma)$ for $\sigma\in\Loo$ are precisely the isomorphism-invariant Borel classes of structures on $\om$. Their isomorphism relations may be non-Borel.

For equivalence relations $E,F$ on standard Borel spaces $X,Y$, a Borel reduction of $E$ to $F$ is a Borel map $a:X\to Y$ such that $x\mathrel E x^\prime$ if and only if $a(x)\mathrel F a(x^\prime)$. We write $E\cB F$ if there are Borel reductions $a:X\to Y$ and $b:Y\to X$ such that
\[
 b(a(x))\ E\ x,\qquad a(b(y))\ F\ y.
\]
This is \emph{classwise Borel isomorphism}, in the terminology of \cite{CMM}. It implies Borel bireducibility. Write $E\Bor F$ if a Borel bijection from $X$ onto $Y$ preserves and reflects equivalence.

Our first theorem puts all the degrees attainable by complete theories into the space of completions of one theory. The language of this theory consists of adjacency alone. The completion varies with the input sentence. We use all of its countable models, with no additional restriction on their presentations.

\begin{mainthm}\label{main}
There is a decidable first-order theory $H$ of infinite simple graphs with the following properties.
\begin{enumerate}[(i)]
\item Every model has diameter three. Every homomorphism between models of $H$ is an elementary embedding. Each completion of $H$ is small.
\item For every $\sigma\in\Loo$ with $\Mod(\sigma)\ne\varnothing$, the following are equivalent.
\begin{enumerate}[(a)]
\item The number of isomorphism types in $\Mod(\sigma)$ differs from two.
\item $\Iso(\sigma)$ is Borel bireducible with $\Iso(T)$ for some complete first-order theory $T$.
\item $\Iso(\sigma)\cB\Iso(T)$ for some completion $T$ of $H$.
\end{enumerate}
\item For computable infinitary $\sigma$ as in (ii) satisfying (a), the completion in (c) can be chosen decidable. If there are infinitely many isomorphism types, an index for such a theory is computable uniformly from the syntax.
\end{enumerate}
\end{mainthm}

Here a theory is small if it has at most countably many complete types over the empty set in each finite arity. Decidability refers to the set of consequences. The maps between models in (iii) are Borel. The exclusion in (a) is Vaught's two-model theorem. Conversely one can conjoin all the axioms of a first-order theory in $\Loo$, effectively for a decidable theory. Thus the theorem gives equality of the two spectra after this single exclusion, also with effective inputs on both sides.

\begin{mainthm}\label{space}
Let $X=\Mod(\sigma)$ be nonempty, with $m$ isomorphism types. There exists a complete first-order theory $T$ with $\Iso(\sigma)\Bor\Iso(T)$ if and only if
\[
 m=1\qquad\text{or}\qquad
 m>2\ \text{ and every model in }X\text{ has }2^\om\text{ copies on }\om .
\]
In the affirmative cases $T$ can be taken in the graph language. If every model has continuum many copies, $T$ can be a completion of $H$.
\end{mainthm}

\subsection*{Consequences for countable equivalence relations}
A Borel equivalence relation is countable if each class is countable. A relation is essentially countable if it is Borel reducible to a countable Borel equivalence relation, and smooth if it is Borel reducible to equality on $2^\om$.

\begin{cor}\label{e0}
Every countable Borel equivalence relation with at least one class and with class count different from two is classwise Borel isomorphic to isomorphism on all countable models of a small complete theory of graphs. For eventual equality $E_0$ on $2^\om$ the theory can be decidable.
\end{cor}
\begin{proof}
We give a direct classwise version of \cite[Theorem~1.1]{Marker} for the infinitary input. Take the domain of the relation $E$ to be a Borel subset $Z$ of $2^\om$. Write $E$ as a countable union of graphs of partial Borel functions $f_i$ by Lusin--Novikov. In a structure on $\om$ designate a nonempty set of points and give each of them a distinct label in $Z$ by unary bit predicates. The remaining points form an infinite set with all bits zero. Require all designated labels to be $E$-equivalent and the set of labels to be closed under every $f_i$ where defined. Borel tests on finitely many labels are countable Boolean combinations, iterated along a well-founded tree, of tests on bits. Thus these conditions are expressible in $\Loo$. From $x$ enumerate the distinct defined $f_i(x)$ and add the blank points. In reverse read the label of the first designated point. Both operations are Borel and the labels are exactly one class.

For $E_0$ give every point a distinct binary sequence, require pairwise eventual agreement and require closure under flipping any one bit. These are computable infinitary conditions. Listing all finite flips of a sequence gives the forward map. Apply Theorem~\ref{main}.
\end{proof}

If completeness is dropped, the two-class degree is realized as well. Take the first-order disjunction specifying an edgeless or a complete graph, together with the axioms of infinity. This settles the countable-relation question in \cite[\S1]{Marker}.

The answer to Gao's question is positive, since
$=_{\R} <_B E_0 <_B {=^+}$, where $=^+$ compares sequences of reals by equality of their ranges \cite[Remark~11.2]{Problems}. The question about essential countability and smoothness \cite{OP} has a negative answer. For comparison, Marker's lower bound for a theory with uncountably many types is $=^+$, and the classifications for colored linear orders \cite{Rast} and o-minimal theories \cite{RS} exclude $E_0$.

\subsection*{Controlling all models of the target theory}
Faithful Borel completeness, as in the recent theorem on Boolean algebras \cite{GHM}, allows one to work on the saturation of the image of a reduction. Our target must account for every model of the chosen completion. The main tool for controlling the extra models is the transfer of Conant, Freitag, Harrison-Trainor and Terry \CF. Their Theorem~1.1 treats a thin class with uncountably many isomorphism types, where thin means that there is no perfect set of pairwise nonisomorphic models. It gives a Borel decoding in a many-sorted language outside countably many types of models. Their commentary discusses sentences with only countably many back-and-forth types at each level and points out the relevance to Borel degrees. They also give a nonthin example for the finite-ideal step at the end of their \S2.

We use the construction in \cite[\S\S2--7]{CFHT}. The first obstacle is that the finite structures in its input have to come from a countable list \emph{in the full language}. Naming all subformulas on their tuples can give continuum many structures even on one point. We put each truth value on a separate element. The presence of this element in a finite diagram determines which bit has been exposed. The witnesses needed to enforce the semantics still have the finitary form required in \CF. Local tests in place of semantic extendibility make the construction effective even for a sentence whose satisfiability is unknown.

There are two further issues. A bijection on quotients induced by a Borel decoding need not supply a Borel lifting of its inverse. We construct this lifting through the successive realization steps. And in a direct one-sorted encoding the elements in no sort give an independent multiplicity for \emph{every} isomorphism type. We use the existing value order to place the sorts in quotients of fixed infinite fibers. Only a countable disjoint summand remains.

We then apply the triangle coding of Ackerman, Freer and Knight \AF. They use it to construct a specific decidable counterexample to Vaught's conjecture. The encoding, the reconstruction from the centers, the homomorphism argument and the deletion of partner edges are due to them. We apply the encoding to a family of Morleyized center structures and prove completeness and smallness by matching finite families of triangles over complete center types. A compact parameter space turns the outputs into all completions of one decidable theory. Sections~\ref{sec:copies}--\ref{sec:games} treat actual bijections of presentations, uniformity in families, and a variant in which any prescribed finite number of back-and-forth rounds fails to distinguish the completions.

\section{Local records for an infinitary sentence}\label{sec:records}

We use standard facts about countable structures and descriptive set theory as in \cite{Gao,Kechris,MT}. All extra countable universes in the constructions are coded by subsets of $\om$. We enumerate an infinite such set in increasing order when a copy on $\om$ is wanted. A countable list of Borel tests, the first successful test on such a list, and recursion over finite stages with Borel operations all give Borel maps.

\begin{lem}\label{records}
For a sentence $\sigma\in\Loo$ there is a countable relational language with a countable hereditary list of finite structures $\mathcal L$ and a sequence of requests
\begin{equation}\label{req}
 \forall \bar x\,\exists\bar y\, Q_i(\bar x,\bar y),\qquad i\ge 1 ,
\end{equation}
where the $Q_i$ are finitary and quantifier-free. Let $\K$ consist of the countable structures all of whose finite induced substructures are in $\mathcal L$ and which satisfy all the requests. These structures are infinite and their isomorphism relation is classwise Borel isomorphic to $\Iso(\sigma)$.

Finite structures on the list have finite codes, with decidable validity, restriction and atomic diagrams relative to the syntax of $\sigma$. The requests are uniformly computable relative to that syntax.
\end{lem}
\begin{proof}
Replace functions and constants by their graph relations, adding totality and uniqueness to the sentence and quantifying the values of terms in atomic formulas. This preserves isomorphisms and has Borel translations in both directions. Use atoms, negations, at most countable disjunctions and single existential quantifiers. Fix an ordered variable context for every subformula occurrence. We may carry unused variables along and rename bound variables to keep them fresh. Each immediate subformula is evaluated by the corresponding projection of the current assignment, with the additional variable in the existential case.

Use an object predicate $O$. For each original relation and each occurrence of a subformula introduce a kind $j$ of record, with arity $r_j$ equal to the relation arity or the length of the context. Use unary predicates $T_j$ for the kinds, a common truth predicate $V$, relations $A_j(z,\bar a)$ of arity $1+r_j$, and unary predicates $B_l$ for branch numbers $l\in\om$. There are no original relations on the objects.

The local list is specified by the following conditions on a finite set.
\begin{enumerate}
\item Each point is an object or belongs to exactly one record kind. Objects have no truth or branch mark. Only a true disjunction record carries a branch number, and it carries exactly one, the index of an existing disjunct. In particular an empty disjunction is false. Each $A_j$ gives a partial matching between records of kind $j$ and tuples of objects. No record or tuple occurs twice in that matching. The record for the sentence, if present, is true.
\item Compare records on corresponding assignments whenever their associations are present. An atomic formula agrees with the appropriate relation record, or with equality for an equality atom. A negation has the opposite truth value to its child. For a disjunction each true child forces the parent true. A parent marked $l$ requires child $l$ to be true and each earlier child to be false. For an existential quantifier each true instance of the child forces the parent true.
\end{enumerate}
Every comparison in the second condition uses only the records being compared, together with their associations and parameters. The conditions survive restriction. In particular a record may lose its association when a parameter is removed.

The requests impose arbitrarily large finite lower bounds on $O$, and make every matching total on both sides. For instance, for each $j$ include
\[
 \forall\bar a\,\exists z\,
 \left(\neg\bigwedge_h O(a_h)\ \lor\ A_j(z,\bar a)\right)
 \quad\text{and}\quad
 \forall z\,\exists\bar a\,(\neg T_j(z)\lor A_j(z,\bar a)).
\]
Empty tuples are allowed. Finally for $\theta(\bar x)=\exists y\,\psi(\bar x,y)$ include
\[
 \forall z\,\bar x\,\exists y\,w\
 \left(\neg(A_\theta(z,\bar x)\land V(z))
       \ \lor\ (O(y)\land A_\psi(w,\bar u)\land V(w))\right),
\]
with $\bar u$ the required assignment from $\bar x,y$. There is no designated object witness.

In the limit every required comparison is available. Induction on syntax gives the true satisfaction relation and makes a branch number the least true disjunct. The objects with the relations read from their records form a model of $\sigma$. Conversely every such model has the expansion with one record per kind and tuple. Every isomorphism lifts uniquely and every isomorphism of expansions restricts to one on objects. Satisfaction for each fixed occurrence is Borel by induction, and least branch numbers and associations are found by countable search. This proves the assertion about maps.

On a finite set store at each point its kind, truth bit, possible branch number and possible associated tuple. All other atomic facts are false. This describes the full induced structure in a finite code. Checking the conditions compares only present records and their indicated branches. A request can also be evaluated on any tuple in this code. No check asks whether the code has an extension to a model.

For effectiveness we use a well-founded syntax tree with the node operations, variable contexts and indexing of children given in the code. In a computable presentation a computably enumerable disjunction may be indexed by enumeration stages with false disjuncts in unused positions. Carrying the entire finite context from the ancestors avoids any need to compute which variables actually occur below a node. Index the requests by their kinds and nodes, padding unused indices with tautologies. This gives the asserted uniformity.
\end{proof}

\section{Finite ideals and arbitrary tables}\label{sec:ideals}

We describe the finite input to the rest of the transfer. A \emph{diagram} is a nonempty finite join-semilattice with a natural number on each pair $(s,t)$ with $s\le t$, including the diagonal. The closed parts are the empty set and the principal ideals $\dd t$. Two principal ideals with nonempty intersection have a greatest common element, the join of all the elements of their intersection. Restrictions simply retain the colors. Fix an effective list $(D_i)_{i\in\om}$ without repetitions up to isomorphism of all such diagrams.

For $q\in 2^\om$ form a table $\B(q)$ as follows. Include the singleton of diagonal color zero, and no other diagram having a zero diagonal color. For positive diagonal colors require $q(2i)=1$ for the index $i$ of each principal ideal, including the whole diagram. The odd bits are free. At level $n\ge1$ take the retained members among the first $n$ diagrams, all their nonempty closed parts, and the zero singleton. Call this finite table $\B_n(q)$. It increases to $\B(q)$ and is computable using finitely many bits of $q$.

Let $\D_q$ be the class of countably infinite colored join-semilattices on $\om$ all of whose principal ideals are finite and belong to $\B(q)$. We regard a color as a single natural number in the coding of structures. The set of pairs $(q,D)$ with $D\in\D_q$ is Borel. The extra singleton cannot occur in an infinite member, since each element has a strict upper bound.

\begin{prop}\label{table}
From the syntax of $\sigma$ one can compute $q$ such that
$\Iso(\sigma)\cB\Iso(\D_q)$. This includes the case that both classes are empty.
\end{prop}
\begin{proof}
We implement \cite[Definition~2.1]{CFHT} with the local list from Lemma~\ref{records}. A positive diagonal color at $s$ codes a nonempty structure from $\mathcal L$ with universe an ordered list of positions. A color at $t<s$ codes an injection of the list at $t$ into the list at $s$ inducing the structure at $t$. Require composition of these injections. Use canonical codes, with no unused data. Within a principal ideal the positions in its top list serve as actual labels. Write $D_s^*$ for the ordered list of labels at $s$, also using this notation for its range. The order on a lower list need not be induced by the upper order.

Let $h(s)$ be the maximum number of strict steps ending at $s$, and $\ell_s(t)$ the maximum number from $t$ to $s$. Allow a formal empty bottom $*$ with $\ell_s(*)=h(s)+1$. Put $L_s=\bigcup_{u<s}D_u^*$. Declare a diagram admissible when it has the indicated format and satisfies at each $s$ both conditions below.
\begin{enumerate}
\item For $i\le h(s)$ every input tuple from $L_s$ in \eqref{req} has witnesses in $D_s^*$, evaluated in the local structure at $s$.
\item For $t<s$, including $*$, consider every admissible diagram $B$ of $m$ vertices with $2m\le\ell_s(t)$ using labels from $L_s$ with their induced structure. For every identification of $\dd t$ with a closed part of $B$ preserving actual labels in order, there must be a copy of $B$ as a principal ideal strictly below $s$, extending this identification and preserving all the labels.
\end{enumerate}
This is finite recursion on the number of vertices. In the second test all lists consist of distinct labels from a fixed finite set and their structures are prescribed. Admissibility passes to principal ideals. Set $q(2i)$ according to admissibility and take the odd bits zero for now.

We explain why the change of local list preserves the two directions of \cite[Lemma~2.2 and Proposition~2.3]{CFHT}. In an infinite diagram take the direct limit of the lists by the specified injections. Compare positions at two vertices by mapping them to their join. Every finite set of labels lies in one list and therefore passes the local tests. Above any given vertex one can build chains of arbitrary finite length by taking joins with vertices outside the current finite ideal. Applying the first condition high enough gives every request, including those on empty inputs. Hence the limit belongs to $\K$.

Over $M\in\K$ one can successively add a new top to an admissible diagram, keeping all old principal ideals and including any prescribed finite set of elements of $M$ in the new top list. For clarity, the argument of \cite[Lemma~2.2]{CFHT} first places the top $s$, then meets the copy demands by gluing in each requested diagram below $s$ over exactly the specified ideal. Across the two differences the only common upper bound is $s$. Joins in the old part and the attached part are preserved since the shared ideal is downward closed with a greatest element when nonempty. The labels strictly below $s$ do not change. Old distances to $s$ do not increase. A detour from the shared ideal through a new copy has at most $m$ steps after its last old vertex, whereas the old route through $t$ had at least $2m$. From the formal bottom an entirely new route has at most $m+1\le 2m$ steps. New vertices have distance at most $m$, so further demands over them have size at most $m/2$. The process terminates. Now include the requested labels, all the old labels and witnesses to the first condition in the top list, making it nonempty. The use of $L_s$ in both tests allows this last step. All local structures used in the construction are induced in $M$.

Repeat this procedure along an enumeration of $M$, starting with the empty part. For uniqueness, identify two limits by a given isomorphism. Any admissible enlargement of a matched principal ideal with specified actual labels can be copied on the other side. Take an upper bound of the old top and owners of the finitely many labels, then go far enough above it for the second condition to apply. This works over the empty part too. Alternately taking the join with the next vertex on either side gives an isomorphism of diagrams lifting the given isomorphism.

The direct limit uses least representatives of equivalence classes of positions. For realization, search at each step for the first finite extension over actual labels satisfying the prescribed top and old-ideal conditions. The candidates are countable and their tests Borel. Thus both maps are Borel. Composing with Lemma~\ref{records} proves the claim.
\end{proof}

\section{The path construction and its Borel realization}\label{sec:path}

We now use the later stages of \CF. We specify the interface in detail since we need arbitrary tables, a Borel map in the realization direction, and control of the exceptions as the table varies. In a family, \emph{jointly Borel} means Borel on the total space with the parameter as a coordinate. A disjoint sum $E\sqcup F$ has no comparisons between its two summands.

\begin{prop}\label{path}
For every $q$ there is a complete small many-sorted first-order theory $U_q$ in a common language, uniformly decidable relative to $q$, with
\[
 \Iso(U_q)\ \cB\ \Iso(\D_q)\sqcup\idw.
\]
Both liftings are jointly Borel. There is a value sort $I$ with a dense linear order without endpoints and constants $t_1<t_2<\cdots$. All sorts are nonempty. Any two countable models have isomorphic reducts through each fixed finite level, retaining the order and the corresponding initial constants.
\end{prop}

\subsection{The input used in the construction}

In \cite[\S3]{CFHT} take the tables $\B_n(q)$ of Section~\ref{sec:ideals}. In that section and the subsequent construction the data used from a diagram are its finite join-semilattice, the decorations with their isomorphisms, and the restrictions to principal ideals. In particular, closure of a nonempty set inside a block is the ideal of its join. Restrictions commute with this operation. The color tables provide exactly these data. There is no requirement that a listed diagram extend to an infinite diagram.

We recall the relevant parts of the construction and the results we use. The base has the order $I$, a singleton root and sorts $X_n$ for the nodes of a tree at positive levels with parent maps $\pi_n$. At a node $u$ of level $n$ there is a set $V_u$ of representatives. Certain finite subsets, called blocks, carry diagrams from $\B_n(q)$. Their nonempty closed parts occur with the prescribed restrictions. Intersections are closed parts of both blocks with agreeing data. A nonempty finite set is resolved if it is contained in a block and pending otherwise.

Here are the closure and amalgamation facts needed below. For $b$ the maximum block size at this level, take $a>2^b$ and a sufficiently large multiple $N$ of $a^b$ so that $F(j)=N(1-a^{-j})$ has increments at least three up to $b$. At a node one records an integer $d(W)$ on each finite set. On every finite set of representatives the values are union sizes of sets of at most $N$ auxiliary symbols per representative. The symbols themselves are not part of the language. Put $\delta(W)=d(W)-|W|$ and require $\delta(W)\ge\lceil\log_2(|W|+1)\rceil$. A finite set $A$ is strong if $\delta(W)>\delta(A)$ for every proper finite superset $W$. Blocks must be strong, and within a block $d(W)=F(|\cl(W)|)$, with empty closure for the empty set.

By \cite[Lemmas~3.1--3.3]{CFHT}, finite sets have least strong enlargements, denoted by $\operatorname{sc}(W)$, which agree with closure inside a block and are preserved by strong inclusions. A block and its closed parts support the prescribed table. Nodes amalgamate over a finite strong common part by aligning the symbols there, separating the others, and retaining the blocks of the two sides. The calculations use submodularity of union size, the closure operation just described, and the restriction rule on intersections. In the block calculation the multiplicities are indexed by the closed parts of the block. No condition on the labels behind its decoration is used.

On an edge to a child $v$ there is a partial map $f:V_u\to V_v$. Its domain meets a block in a closed part, mapped isomorphically to a block if nonempty. Write
\[
 W^+=\operatorname{sc}_{V_v}\big(f[W\cap\operatorname{dom}f]\big).
\]
Pending $W$ have deadlines $\lambda_u(W)>t_n$, monotone under inclusion among pending sets. When $W$ and $W^+$ are pending require $\lambda_v(W^+)\le\lambda_u(W)$. A finite closed configuration includes the root and ancestors of its nodes, finite strong sets at these nodes and all forward images on its selected edges, with missing images recorded. It also records the finitely many order parameters. Such configurations close finite selections by passing from parents to children.

Use the extension axioms of \cite[\S4]{CFHT} over every assignment of order parameters of the specified order pattern. Lemma~4.1 there amalgamates a finite configuration with a possibly countable one over a finite closed part. On shared edges take the union of the maps, on an edge present on just one side keep that side's map. The block rule on such an edge follows from closedness of the intersection with the common part and transitivity of restriction. Deadlines of mixed sets are chosen above the necessary lower bounds. Proposition~4.2 there gives a unique countable base over each fixed countable order with constants, with onto parent maps. Its back-and-forth also matches any two finite paths of the same length over the full order, since the paths with no representatives selected are closed configurations. The same proposition gives uniqueness through each finite level when only the initial constants are retained. The extension axioms supply representatives at every positive level.

\subsection{Cofinal paths and the added sorts}

Suppose $(t_n)$ is cofinal and a path in the base is given. Iterate the partial maps, keep representatives carried forever, and identify two if their images eventually agree. By \cite[Lemma~5.1]{CFHT}, iteration of $W\mapsto W^+$ starting with any finite set eventually gives empty sets or blocks carried isomorphically forever. Indeed a pending nonempty sequence cannot persist past its first deadline, a resolved set gives a block or the empty set at the next step, and block sizes thereafter cannot increase. Thus every finite set of surviving classes is seen in a stable block. Read its joins, colors and principal ideals there. On passing to a common later level the intersection rule makes the readings independent of the block. This gives the diagram of \cite[\S5]{CFHT}, either in $\D_q$, a single finite listed diagram, or empty.

By \cite[Lemma~5.3]{CFHT} a diagram isomorphism lifts to an isomorphism of bases carrying one path to the other. The matching argument there takes a cut sufficiently far along the paths that the enlarged tail is empty or a principal ideal carried unchanged. Its target copy is the ideal of a representative of the corresponding top class. Old tail representatives have merged into that copy by a sufficiently late cut. At the cut the diagram isomorphism preserves all colors and the canonical $d$-values. The closed extension axiom then matches the part below the cut. This explains why the lifting lemma applies to the present decorations, including the finite and empty cases.

For the added sorts use \cite[\S6]{CFHT}. Starting with the singleton $A_0=X_0$, add sorts $A_n$ with projections $p_n:A_n\to A_{n-1}$ and labels $\beta_n:A_n\to X_n$ commuting with the parent maps. Each carries an ultrametric similarity with values in $I$, with $\infty$ on the diagonal. Closed and open $t$-balls use similarity $\ge t$ and $>t$, respectively. Projections are onto and map every closed ball onto the ball of the same threshold about its projection. In each fiber every closed $t$-ball contains infinitely many open $t$-balls, and each open ball realizes all labels above the preceding label. Name a closed $t_n$-ball $C_n$ at each level with $p_n[C_n]\subseteq C_{n-1}$. These axioms together with the base give $U_q$.

Write $C_{n,m}$ for the projection of $C_m$ to $A_n$ for $m\ge n$. When the constants are cofinal and the nested balls at every level have nonempty intersection, their unique intersection points form a compatible sequence whose labels give the path. Lemma~6.1 of \CF\ lifts a path-preserving base isomorphism by matching the points successively. It extends each finite isometry respecting labels and projections after the previous level is matched, with the ball predicate temporarily forgotten. In particular, to match the first $h$ levels take a center of $C_h$ on each side and project down. Match the resulting finite paths of labels, then these centers and their projections. This proves finite-level uniqueness and hence completeness, as in \cite[\S7]{CFHT}. Existence over every base follows also from the product construction below.

All these axioms can be enumerated relative to $q$. Reserve symbols for all possible finite decorations and numerical tables, making unused predicates empty. Every level uses a computable finite list of allowed blocks. For a $j$-element set, failure of strength has a witness of size at most $2^{Nj}-1$ by the growth bound on $\delta$. The same bound suffices for a least strong enlargement by minimizing $\delta$ and maximizing size at the minimum. Thus one can write the strength and closure formulas and test finite configurations effectively. On $j$ elements at most $jN$ auxiliary symbols are needed to check the union table. Closedness on selected edges uses the images and negated existence of missing images. This suffices to enumerate the finite extension schemes, as well as the local and ball axioms. Completeness gives a decision procedure by searching for proofs of a sentence and of its negation.

\subsection{Borel maps in both directions}\label{sec:maps}

The good part is the cofinal case with all intersections nonempty and the recovered diagram infinite. The tests for cofinality and representation use only countable quantifiers over the presentation. Choose the unique points, read the path, test perpetual survival and eventual agreement, and take least representatives. For a finite tuple of survivors, search for a later block containing their images that continues isomorphically forever. The stable block assertion ensures success, and the test involves only countable operations. This gives the jointly Borel decoding, as in \cite[\S7]{CFHT}.

For the other direction we detail the choices in \cite[Lemma~5.2 and \S6]{CFHT}. Fix enumerations for all the discrete data. Use $I=\QQ$ with $t_n=n$. Exhaust the input diagram $D$ by ideals of joins of successive initial segments of its enumeration. Slow this exhaustion down to give $B_n$ empty or listed at level $n$, advancing one step when the next ideal is on the level table. The following steps realize $D$.
\begin{enumerate}
\item On one path put all vertices of $D$ at every positive level, with identity transport between positive levels. Use $B_n$ and its nonempty closed parts as blocks, with canonical union sizes inside $B_n$. Give each outside vertex $N$ private symbols at this level. For pending $W$ use as deadline the first $t_m$ with $W\subseteq B_m$. At the next level the strong closure adds only the closure inside $B_{n+1}$ of the part already there, by the private symbols. This verifies the deadline inequality. All steps are Borel, including the search for $m$.
\item Meet the base extension axioms by successively amalgamating finite configurations. Schedule each pair of finite configurations, assignment of rational parameters and candidate finite embedding of the old part infinitely often. Check the antecedent in the current countable presentation, skipping inapplicable requests. Use fresh numbers for new elements. The test is Borel by the closed-copy formulas. To see explicitly that the amalgam can be taken Borel, at a common node align the auxiliary symbols used on the finite common part. On a countable side realize the union sizes along the increasing finite initial segments. On each finite set the sizes of all unions determine the multiplicities of all nonempty membership patterns by inclusion-exclusion. Thus any next realization can be renamed to extend the previous one on the symbols already used. Choose the first such finite realization at each step. Align on the overlap by the same rule and keep the remaining symbols disjoint.

For the mixed deadlines use the finite common tree in decreasing depth, and at each node increasing set size. Take the first rational above the level constant, the deadlines of pending proper subsets and the deadlines of pending nonempty image closures on common child edges. These are finitely many bounds. On a one-sided edge the image closure is that of the subset on that side. If pending and nonempty, its bound is already supplied by that subset's deadline. The countably many assignments of a fixed size at a node do not depend on one another.

In the union, violations of strength are finite and decisions on old edges persist. A finite closed instance in the union was closed at a stage containing it. The schedule therefore suffices. As in the last paragraph of \cite[Lemma~5.2]{CFHT}, a newly added representative on the chosen path dies or enters the old side by the first path edge leaving the finite common tree. Induction on the stage shows that it contributes no new surviving class. All original vertices stay distinct and eventually have their prescribed ideals.
\item Put $A_n=A_{n-1}\times\NN^{(I)}$, using finitely supported functions. The similarity is the minimum of the similarity downstairs and the first coordinate of disagreement of the functions, with identical functions contributing $\infty$. Projection has the required ball property. Varying the coordinate at $t$ gives the infinitely many open subballs, and varying coordinates above $t$ gives infinitely many points in each. In each fiber enumerate the requests for every permissible label in every open ball and use the first fresh point. Give any remaining point the first permissible label. The latter test is a countable intersection. Choose successive points over the preceding ones with the prescribed path labels and mark their closed $t_n$-balls. They are the unique intersection points at their levels.
\end{enumerate}
Each instruction is Borel also in $q$. The lifting of diagram isomorphisms proved above implies that realization after decoding returns an isomorphic model. This is where a Borel realization, in addition to surjectivity on isomorphism types, is needed.

\subsection{An enumeration of all exceptions}\label{sec:exc}

Let $F=\{i\in I:(\forall n)\ i>t_n\}$ and let $k$ be the first positive level with $\bigcap_{m\ge k}C_{k,m}=\varnothing$, taking $k=\infty$ if there is none. The following are complete invariants off the good part.
\begin{enumerate}[(1)]
\item If $F=\varnothing$ and $k<\infty$, record $k$.
\item If $F\ne\varnothing$, record whether $F$ has a least element and record $k$, possibly $\infty$.
\item If $F=\varnothing$ and $k=\infty$ with finite recovered diagram, record the empty diagram or its index in $\B(q)$.
\end{enumerate}
Indeed, \cite[Proposition~6.3]{CFHT} gives the first two classifications, retaining in (1) a finite label path through level $k-1$. This path can be matched over the full value order by the closed-configuration observation above. In (2) the proof there matches represented balls using a threshold above every constant, so there is no additional label invariant. Case (3) follows from the same path lifting as for infinite diagrams.

All listed possibilities occur, with jointly Borel representatives. For (3) use the previous realization with a finite diagram, keeping the exhaustion constant after it enters the table, or always empty. For (2) append a final segment $\QQ$ or $1+\QQ$ to the order used above. When $k=\infty$ use any path and compatible points. To realize a finite $k$ in (1) or (2), use the product construction with compatible centers up to level $k-1$. For $m\ge k$ choose the center of $C_m$ with those lower coordinates, with $k$-th function coordinate
\[
       f_m=\mathbf 1_{\{t_j:k\le j<m\}},
\]
and with all higher coordinates zero. Consecutive centers agree after projection at every function argument below $t_m$ when compared at level $m$. Their balls are compatible. A point in the intersection at level $k$ would require infinite support, while all earlier levels are represented.

The cases and data are Borel tests. Enumerate the codes of the three lists together in natural number order, skipping invalid codes. Validity only needs finite table information, and (1) ensures an infinite list. The resulting numbering and realization give exactly the summand $\idw$ in Proposition~\ref{path}.

Finally every countable model has a countable elementary extension in case (2) with $k=\infty$. As observed at the end of \cite[\S6]{CFHT}, add to its elementary diagram an upper bound above all constants and compatible points in all the projected balls. For a finite part, project a center from a sufficiently high level and choose a sufficiently high bound. Apply compactness and downward L\"owenheim--Skolem. Thus at most two countable models together realize every finite-arity type over the empty set in each tuple of sorts. This proves smallness and finishes Proposition~\ref{path}.

\section{A single sort without new multiplicities}\label{sec:sort}

A direct translation with one unary predicate per sort permits additional elements belonging to no sort. Their number would give a product with a countable factor. We need only the disjoint sum from Proposition~\ref{path}.

\begin{lem}\label{sort}
There are complete small one-sorted relational theories $S_q$, uniformly decidable relative to $q$, such that $\Iso(S_q)\cB\Iso(U_q)$ jointly in $q$.
\end{lem}
\begin{proof}
List all sorts other than $I$ as $S_1,S_2,\ldots$ in a fixed order. Partition the universe into $I$ and $D$ and put a surjection $\rho:D\to I$ with infinite fibers. Use graphs for functions and singleton predicates for constants. Set
\[
 D_j=\{x\in D:t_j<\rho(x)<t_{j+1}\}.
\]
Put an equivalence relation $F_j$ on $D_j$, false elsewhere, such that each class meets every fiber over $(t_j,t_{j+1})$ in infinitely many points. These are first-order schemes with one requirement for each finite lower bound. Interpret the $j$-th sort by $D_j/F_j$, using $I$ itself for the value sort. Put in all the pullbacks of the relations of $U_q$, false outside their designated domains and invariant under change of representatives. Require the quotient translations of all the axioms of $U_q$.

To represent a countable model, over each $i$ in the $j$-th interval put countably many copies of each member of $S_j$. Elsewhere put countably many pure points over $i$. Every quotient isomorphism lifts by matching these fiber pieces separately and matching the remaining fibers as pure sets. Conversely every isomorphism descends. These are jointly Borel operations on presentations by countable interval tests, enumeration of copies and least representatives for quotients.

A sentence sees finitely many symbols. Take a level high enough for the corresponding quotient sorts and relations and all interval endpoints it needs. Match the quotient reducts through this level by Proposition~\ref{path}. Over intervals for the sorts in use match fiber pieces as above, and over the remaining values match the whole fibers as infinite sets. This gives an isomorphism for the symbols of the sentence. Completeness follows, and the axioms are uniformly enumerable relative to $q$. The elementary-diagram argument at the end of Section~\ref{sec:exc} works in the quotient interpretation by naming representatives. Since each quotient model has only one countable presentation up to isomorphism, at most two countable models again suffice to realize all types.
\end{proof}

\section{One decidable theory of graphs}\label{sec:graph}

We first arrange a compact family of center theories. Then we give the graph construction and show that it works simultaneously for all parameters.

\subsection{The center theories}

Extend the language to a common computable relational language, interpreting unused predicates as empty. For $p\in 2^\om$ start with the following theories.
\begin{enumerate}
\item For $p=0\cat q$ take $S_q$ from Lemma~\ref{sort}. Here $\cat$ denotes concatenation.
\item For $p$ beginning with $10$ take the theory of a dense linear order without endpoints.
\item For $p=(1,1)\cat u$ take a dense linear order without endpoints with increasing constants $t_1<t_2<\cdots$, coded by singletons. Reserve for each $j\ge0$ a group of $j+1$ unary predicates. Activate the group if the first 1 of $u$ is in position $j$, starting at zero. An active group partitions the order into dense colors, with every $t_n$ in its first color. If $u$ is identically zero no group is active.
\end{enumerate}
Each activation test reads finitely many bits. In the third case any two countable models agree through finitely many constants by back-and-forth for a finite dense coloring, starting with the order- and color-preserving match of the named points. This gives completeness. With $j+1$ active colors the final segment above all constants may be empty, nonempty with no least member, or have a least member of one of the $j+1$ colors. For existence use a densely colored copy of $\QQ$ with a cofinal sequence of constants of the first color, followed by the chosen tail. Back-and-forth in the successive intervals and on the tail gives uniqueness in each case. There are $j+3$ models up to isomorphism. Without active colors there are three. Thus the last two cases give all the allowed finite numbers, by computable parameters, and are small.

Add unary predicates $P_i$, interpreted as the whole set if $p(i)=1$ and empty otherwise. Take a relational Morleyization, using a relation for each formula of the language so far, with an unused variable for sentences. Write $S^*(p)$ for the result. These definitional expansions preserve smallness, the classwise correspondences, and uniform decidability relative to $p$. Evaluating the new predicates is jointly Borel. Any embedding between two such center structures forces equality of their parameters and is elementary.

\subsection{The triangle construction}

We use T1--T3 and the graph-move lemma of \AF. We give the details needed for replacing their particular center theory by arbitrary complete theories in a common countable relational language. All center structures here are infinite.

In a simple graph require every vertex to lie in a triangle. In each triangle exactly one vertex must lie in a second triangle. This is its \emph{center}, and the other two vertices are its \emph{tips}, partners of one another. Require every edge incident to a center to lie in a triangle. The centers form an independent set, each tip belongs to exactly one triangle, and the graph on tips is triangle-free. There are no edges between tips of different triangles at one center. The cross-edges between the tips of two triangles at distinct centers form a matching of size zero, one or two, giving a blank, single or double pair.

Assign effectively to each relation symbol, sign and equality pattern of its arguments a distinct test size $l\ge6$, at least the number of distinct arguments. Use strictly increasing sizes along an effective enumeration. To test a literal on a tuple of centers, list its distinct entries in order of first appearance, extend to $l$ distinct centers, and use one triangle at each. Require single pairs on the cycle
\[
  1,2,\ldots,l-3,1
\]
and on the two attached paths $(1,l-2)$ and $(2,l-1,l)$. Require double pairs everywhere else. The existence of such a configuration is the test. A test within a test must contain the unique cycle of single pairs, hence has the same size. The unequal tails fix two adjacent cycle vertices and the orientation, so all positions are fixed. Every position requires a double pair.

Require exactly one of the positive and negative tests on every tuple with the specified equality pattern. The positive tests define the center structure, on which we impose the given center theory. Finally impose the following extension scheme. Over finitely many complete triangles prescribe a center for a new triangle and all cross-edges to the given triangles. Require fresh tips realizing the prescription whenever the tips stay triangle-free, pairs at one center stay blank, and each newly completed test reports a true literal of the center structure. Only test sizes up to the number of centers involved have to be checked. These are first-order axioms. We denote the resulting theory for a center theory $S$ by $G(S)$.

\begin{lem}\label{graphlemma}
Let $S$ be a complete relational theory with infinite models.
\begin{enumerate}[(i)]
\item $G(S)$ is complete, with $\Iso(G(S))\cB\Iso(S)$. The liftings are uniform Borel operations on the center and graph presentations. If $S$ is small, so is $G(S)$.
\item Any homomorphism between two graphs from this construction, possibly for different center theories with the same tests, is an embedding inducing a center embedding. If the center embedding is elementary, the graph embedding is elementary.
\item The graphs have diameter three. In a computable language the output theory is uniformly decidable from a decision procedure for $S$.
\end{enumerate}
\end{lem}

\begin{proof}
Over a countable center structure schedule the extension requests using its literals. Leave the pairs with triangles outside the request blank, so no extra test involving the new triangle can be completed. Blank requests give infinitely many triangles per center. Each true literal has a realizing configuration. Pad its tuple by fresh centers and put the two tips of each triangle on opposite sides of a bipartition. Use one or both crossing edges as prescribed. This prevents triangles on tips, and the observation about tests inside tests leaves only the prescribed test. The configuration is realized by adding its triangles one by one. This proves consistency, gives the Borel construction, and shows by the same extension scheme that a fixed center isomorphism lifts by back-and-forth between any two countable presentations. The reverse operation reads the definable centers and relations.

For completeness, consider matches of finite families of complete triangles preserving the roles and induced graph and such that the tuples of centers have the same complete center type. Such matches are elementary. Indeed pass to $\om$-saturated elementary extensions on both sides. The interpreted center structures are saturated over finite sets by translating types. To include another triangle, first extend the type match to its center. Every required test on the enlarged finite set of centers now agrees. The extension scheme matches the two tips. This works in both directions and covers every vertex, proving the claim by induction on formulas. The empty match proves completeness. Every $m$-tuple can be covered by at most $m$ triangles. Its type is determined by the finite graph with marked tuple and roles and the complete type of the centers. This proves the smallness assertion.

For (ii) we recall the homomorphism argument from \AF. Given finitely many tips and an independent subset of them, one may take a triangle at a fresh center with one tip joined to just that subset among the given tips and its partner joined to none. There are no new double pairs. If two distinct nonadjacent tips $u,v$ map to an edge, every common neighbor must map to the same vertex $c$, since every edge lies in at most one triangle. Use these requests to build a five-cycle of tips disjoint from and nonadjacent to $u,v$. Each cycle vertex $w$ has a common neighbor with $u,v$ by the request on the independent triple. Thus the cycle maps into the neighborhood of $c$, a matching with possible isolated vertices. This is impossible.

Adjacency to just one of two distinct tips now separates their images. Hence the map is injective on tips. Different triangles at one center remain distinct, so centers, tips and partnerships are preserved. A cross-edge cannot become a partner edge by injectivity on tips and preservation of partners. Such an edge can be required between any two distinct parts, so centers stay distinct. Each tip has a unique center. These facts and preservation of nonadjacency on tips give an embedding. The witnesses of both signs of every relation are preserved, giving an embedding on centers. If this is elementary, the finite matches above prove elementarity on the graphs.

Any two nonadjacent tips have a common neighbor. A tip has a neighbor at every other center by the extension scheme. Two distinct centers are at distance exactly three. Finally the graph schemes are effectively enumerable given the center theory, so completeness yields (iii).
\end{proof}

\subsection{The space of completions}

Put $H_p=G(S^*(p))$, identifying a complete theory with its set of consequences. The map $p\mapsto H_p$ is computable and continuous in the space of complete graph theories, with a computable inverse on its image. Indeed the translation of $\exists x\,P_i(x)$ reads $p(i)$. Set
\[
                         H=\bigcap_{p\in 2^\om} H_p .
\]
To decide a sentence in $H$, branch on the answers to the queries of the uniform oracle decision procedure for $H_p$, answering repeated queries consistently. All branches terminate. By finite branching the computation tree is finite. Accept precisely if every leaf accepts. The image of $2^\om$ is compact. Every complete theory outside it contains a sentence whose basic clopen neighborhood misses the image, and the negation of that sentence belongs to $H$. Thus the $H_p$ are exactly the completions of $H$. Lemma~\ref{graphlemma} and the Morleyization show that every homomorphism of $H$-models is elementary, even though $H$ has continuum many completions.

\begin{proof}[Proof of Theorem~\ref{main}]
For infinitely many isomorphism types take $q$ from Proposition~\ref{table}. The constructions so far give
\begin{equation}\label{sum}
               \Iso(H_{0\cat q})\ \cB\ \Iso(\sigma)\sqcup\idw .
\end{equation}
Choose pairwise nonisomorphic models $M_i$ of $\sigma$, $i\in\om$. Send the extra $i$ to $M_{2i}$ and the orbit of $M_i$ in the original summand to $M_{2i+1}$. Leave all other points fixed. In reverse use the parity of the index on the listed orbits. Each individual orbit is Borel by Scott's theorem, so this absorbs the extra summand. The parameter was computed before this choice. For a finite positive number other than two, use the finite spectra above and pair the finitely many Borel orbits. This gives (a) implies (c), and (c) implies (b) directly.

For completeness we recall the obstruction to (b) when there are two classes. Any such theory would have exactly two countably infinite models up to isomorphism, hence would be small. A small complete theory has a countable atomic model and a countable saturated model, also after naming finitely many elements \cite{MT}. There must be a nonisolated finite-tuple type, as otherwise matching types gives a back-and-forth. The two models are thus the atomic and the saturated one. Name a realization of a nonisolated type in the saturated model, and take a countable atomic model of the expanded theory. Its reduct realizes that type so is saturated. Naming a finite tuple preserves saturation. The expansion is therefore both saturated and atomic, making all types isolated and each finite-arity type space finite by compactness. Restriction to the old language is surjective on types, a contradiction.
\end{proof}

A further uniform consequence is that every formula is equivalent modulo $H$ to a positive existential formula, allowing falsity. For a tuple satisfying the formula, the positive atomic diagram together with $H$ implies the formula on that tuple, by the homomorphism property. Compactness gives an existentially quantified finite conjunction of atoms, with equalities to identify repeated entries. Another use of compactness gives a finite disjunction covering the formula. One can find it by searching with the decision procedure for $H$.

\section{Borel bijections of spaces of copies}\label{sec:copies}

Write $[M]$ for the set of copies of $M$ on $\om$. A finite set $A$ \emph{supports} $M$ if every permutation fixing $A$ pointwise is an automorphism. A countable orbit has finite support. Indeed the closed automorphism group then has countable index in $S_\infty$, hence is open by the Baire category theorem. Conversely, the image of a support determines the copy once its finitely many elements are individually specified. A finite orbit must be a singleton. Move a support to infinitely many pairwise disjoint sets. Two of the resulting copies agree, giving one copy with two disjoint supports. The pointwise stabilizers of these supports generate a group containing all transpositions, by using an outside point for a transposition across the two supports. Closedness gives all permutations.

If $M$ has finite support, there are only finitely many orbits of tuples of each fixed length, by equality patterns over the support. The realized types are dense in the corresponding type space of $\Th(M)$, so that space is finite. Back-and-forth with isolated types gives countable categoricity. This proves the further necessity in Theorem~\ref{space} once we show that every unsupported orbit has cardinality $2^{\aleph_0}$.

\begin{lem}\label{write}
On the Borel set of structures without finite support in any fixed countable language there is a Borel injection
\[
                    J:(M,x)\longmapsto J(M,x)\in[M],
                    \qquad x\in 2^\om .
\]
\end{lem}
\begin{proof}
Use graph relations for functions and constants. Whether a fixed finite set supports a structure is a countable test using the finitely supported permutations fixing that set, by density and closedness. On any finite ordered list of distinct elements record its full induced atomic data as a binary sequence in a fixed order.

We describe how to write bits into a new enumeration of $M$. At each round first put the least unused element into the enumeration. Let $a$ be the prefix now written. Find the least $l$ for which there is a list $b$ of $l$ distinct unused elements such that
\[
            \{\operatorname{diag}(a,b^\pi):\pi\in S_l\}
\]
has at least two members, where $b^\pi$ permutes the list. Otherwise all finitely supported permutations fixing $a$ preserve every atomic fact, making $a$ a support. Choose the first witnessing list in a fixed enumeration. For bit zero append an ordering attaining the lexicographic minimum of the displayed set, and for bit one append one attaining its maximum. Break ties by a fixed order of the permutations. These are Borel operations and the initial compulsory element at every round gives exhaustion.

The output copy determines the bits. After skipping one position, try lengths successively until reordering the next block over the prefix can change the diagram. The first success is the end of the current round, since the length was minimized over \emph{all} possible lists, before choosing the ordering. Comparison with the minimum reads the bit. Write a fixed injective Borel real code of the pair $(M,x)$ by this procedure to obtain $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{space}]
The observations above and Theorem~\ref{main} give necessity. Every model of $H$ has an infinite coinfinite definable subset, its set of centers. Such a structure cannot have finite support. If $X$ has no finitely supported members and $m\ne2$, take reductions $a:X\to Y$ and $b:Y\to X$ from Theorem~\ref{main}, where $Y=\Mod(H_p)$. The maps
\[
 x\longmapsto J(a(x),\operatorname{code}(x)),\qquad
 y\longmapsto J(b(y),\operatorname{code}(y))
\]
are Borel injections. Their images and inverses on their images are Borel by Lusin--Souslin. In the Borel Cantor--Bernstein decomposition the first injection and the inverse of the second induce the same class map. Thus the resulting bijection preserves and reflects isomorphism. For a single countable orbit use the complete theory of the infinite edgeless graph or of the infinite star according as the orbit has one or countably infinitely many members. In the latter case its center determines a presentation.
\end{proof}

More generally, write $E^*$ for the relation on $X\times 2^\om$ which ignores the second coordinate and compares the first by $E$. If $E\cB\Iso(H_p)$, then $E^*\Bor\Iso(H_p)$. In the forward injection write the entire input into the target copy, and in reverse take $y\mapsto (b(y),\operatorname{code}(y))$. All these arguments work jointly with a Borel parameter, keeping it fixed.

\section{Uniformity and its limits}\label{sec:uniform}

Let $Z$ be a standard Borel space and $X\subseteq Z\times\Str(L)$ a Borel set with invariant sections $X_z$. Here $\Str(L)$ denotes all $L$-structures on $\om$. All equivalences in a family are taken within fibers, and joint reductions preserve the parameter.

\begin{thm}\label{fam}
There is a Borel choice $z\mapsto p(z)$ with
\[
                  \Iso(H_{p(z)})\ \cB\ \Iso(X_z)\sqcup\idw
\]
by jointly Borel maps, allowing empty sections. After identifying $Z$ with a Borel subspace of $2^\om$ the parameter map can be a topological embedding.
\end{thm}
\begin{proof}
Represent $Z$ as stated and regard its bits as nullary predicates. Extend $X$ by empty sections off $Z$. Apply L\'opez--Escobar to the one invariant Borel set in this expanded language. In the records for its defining sentence impose the values of the parameter predicates whenever their relation records occur. This amounts to fixing the nullary part of the input structure. Each finite local test reads finitely many bits of $z$. Hence so does the test of a given diagram in Proposition~\ref{table}, including the finite recursion over its copy demands. Store $z$ itself in the odd positions of $q$ and set $p(z)=0\cat q$. The inverse on the image is continuous. The satisfaction recursion runs over one fixed well-founded tree, hence is jointly Borel. All subsequent choices in \eqref{sum} were jointly Borel.
\end{proof}

\begin{prop}\label{uniform}
Suppose every $X_z$ has infinitely many isomorphism types. The following conditions are equivalent.
\begin{enumerate}[(i)]
\item For some Borel $p(z)$ there are jointly Borel maps witnessing $\Iso(X_z)\cB\Iso(H_{p(z)})$.
\item There are Borel choices $M_i(z)\in X_z$, $i\in\om$, pairwise nonisomorphic at each $z$, such that each set $\{(z,M)\in X:M\cong M_i(z)\}$ is Borel.
\end{enumerate}
\end{prop}
\begin{proof}
In (i) the parameters must start with zero. Pull back the representatives from case (1) of Section~\ref{sec:exc} by one reduction and their Borel orbits by the other. The inverse correspondence on classes makes these exactly the sets in (ii). Conversely apply the even-odd reindexing in the proof of Theorem~\ref{main} to the family in Theorem~\ref{fam}, using the Borel sets in (ii).
\end{proof}

Even joint smoothness does not ensure such a choice. Here is an example in which every fiber has continuum many types of models, each with continuum many copies. Code Borel subsets of $2^\om$ by reals $c$ specifying expression trees with complement, countable union, the empty set and bit tests. For example, at every potential node use finitely many bits to choose the operation, and a row of bits whose first 1 specifies the index in a bit test, with no 1 meaning the empty set. Only the children called for by the operation are active. Every real gives a tree, and every Borel set has a well-founded code.

Let a witness for $c$ be either an infinite active branch with an arbitrary bit, or an assignment of truth values on the active tree satisfying the local semantics at input $c$, with the complement of the root value as its bit. This is a Borel family of nonempty sets of witnesses. For well-founded codes the bit is 1 exactly when $c$ is outside the set coded by $c$. A Borel choice would give a Borel set of parameters at which the chosen bit is 1. Evaluating at a well-founded code of that set is a contradiction.

Store a witness and one arbitrary real as constant unary bits on the structure, and add an infinite coinfinite unary predicate. The constant bits classify models within each fiber, so the joint relation is smooth. But no Borel family of complete theories with infinite models in a fixed countable language admits even a parameter-preserving Borel map from its countable models into these sections. Indeed one can choose a model of each complete theory by a Borel Henkin construction. Consistency of a finite diagram of new constants is decided by membership of its existential closure in the theory. The image of this choice would supply the forbidden witness.

\begin{cor}\label{wf}
There is a computable continuous embedding $R\mapsto T_R$ of the compact space of trees on $\om$ into the completions of $H$ such that isomorphism is jointly Borel and
\[
        \Iso(T_R)\ \sim_B\
        \begin{cases}
            \idw &\text{if }R\text{ is well-founded},\\
            E_0 &\text{otherwise}.
        \end{cases}
\]
Thus within this compact family both smoothness and having only countably many isomorphism types are $\Pi^1_1$-complete properties.
\end{cor}
\begin{proof}
Take as input a branch of $R$ coded by constant unary bits for its function graph, together with the structure coding one $E_0$-class in Corollary~\ref{e0}. Requiring each initial segment to belong to $R$ gives a single computable infinitary sentence with tree bits as parameters. Use the construction of Theorem~\ref{fam} directly on this sentence. If there is no branch only the countable summand remains. Otherwise a fixed branch gives the lower bound $E_0$. For the upper bound write each bit of the branch code infinitely often in separate columns, reserving one column for a representative of the $E_0$-class. Repeat also the summand tag and, in the discrete summand, the code of the integer. To compare across parameters repeat the tree bits as well. This gives a joint Borel reduction to $E_0$. The assertion follows from completeness of the set of well-founded trees \cite{Kechris}.
\end{proof}

The infinite-spectrum qualification on the uniform index in Theorem~\ref{main} is necessary. Add to the last input a disjoint alternative with just one isomorphism type by a nullary switch and require all nonparameter predicates other than the switch to be empty on that alternative. Now the input has a single isomorphism type precisely for well-founded $R$ and otherwise has continuum many. Countable categoricity among complete theories with infinite models is Borel. In each arity the sizes of finite families of pairwise inconsistent individually realizable formulas must be bounded, by the Ryll-Nardzewski theorem. A Borel assignment of complete theories preserving the degree on these inputs would decide well-foundedness. For recursive tree indices this test on decidable theories is arithmetical, whereas well-foundedness of recursive trees is $\Pi^1_1$-complete \cite{Sacks}. Hence a uniform effective assignment also fails.

\section{Completions indistinguishable in finite games}\label{sec:games}

The positive existential separation at the end of Section~\ref{sec:graph} is special to that presentation. We give a different graph family with the same spectrum. In the tuple game a move chooses an arbitrary finite tuple on either side, and the reply is a tuple on the other side. The accumulated correspondence must be a partial isomorphism. In the $k$-pebble game each move places or repositions one of $k$ pairs of pebbles, one point chosen by each player.

\begin{thm}\label{games}
Fix $r,k\ge1$. There is a decidable theory $H^{(r,k)}$ of triangle-free graphs whose space of completions is computably homeomorphic to that of $H$. Corresponding completions have Borel isomorphic isomorphism relations on their spaces of presentations, jointly in the parameter, and are small. Between any two models of $H^{(r,k)}$, even of distinct completions, the second player can play
\begin{enumerate}[(i)]
\item $r$ rounds of the tuple game, and
\item indefinitely in the $k$-pebble game.
\end{enumerate}
All these graphs have as finite induced subgraphs exactly the finite triangle-free graphs.
\end{thm}

By induction on formulas the first assertion gives agreement for infinitary sentences built by countable Boolean operations and at most $r$ nested blocks of finite-tuple quantification. The second gives agreement for infinitary sentences using at most $k$ variable symbols. Agreement in the first game for every finite $r$ in the same family would already imply elementary equivalence.

\begin{proof}
Use the construction of Section~\ref{sec:graph} with an infinite graph as center structure. Test just the adjacency symbol with both signs and each equality pattern, using sizes larger than $k$. No additional center relations are named. In the resulting graph delete all partner edges, as in the proposition on deleting partner edges in \AF. Call this operation on the center graph $D$, allowing any presentation satisfying the axioms.

The output is triangle-free. Among nonadjacent distinct vertices two centers have no common neighbor, and partners have exactly one, their center. For a center and a tip at another center, request new triangles at the given center with one tip adjacent to that tip. For a nonadjacent pair of tips other than partners, request new common tip neighbors at fresh centers. Both requests give infinitely many common neighbors. Thus adding edges on nonedges with exactly one common neighbor recovers the triangle structure. Every finite triangle-free graph can be built on tips at fresh distinct centers, with no cross-edges at their partners. These requests complete no tests, since they use no double pairs.

We prove the extra round supplied by $D$. Suppose finite families of complete triangles have been matched isomorphically before deletion, respecting roles. After deletion, one more arbitrary finite tuple can be matched. Discard repetitions and already matched points. Each new point sees at most one matched center. If it sees one, allocate a new triangle at the corresponding center in the target. Otherwise allocate a triangle at a separate fresh center. Represent each new point by one tip of its own triangle, leaving its partner without cross-edges to the configuration. Prescribe adjacency among these tips and to old tips exactly as in the source after deletion.

To check the requests, two new points assigned the same old center are nonadjacent and see no old tips there. No new point sees both tips of an old partner pair, as their only common neighbor was already matched. Therefore the old partner edges, still present when making the requests, create no triangle on tips. The rest of the check follows from triangle-freeness of the copied graph and the blank partners. Each new triangle has at most one cross-edge to each other triangle in the request, so no new test occurs. This proves the assertion. In this last round a new center can be answered by a tip, and a pair of new partners can be split between triangles.

Suppose now the center graphs admit $s$ rounds of the tuple game. For the first $s$ rounds on the outputs, maintain matches of complete triangles. Cover the chosen tuple by adding finitely many such triangles and play their new centers as one tuple in the center game. With the centers matched, reproduce the triangles one at a time. All completed tests read adjacency on matched centers and therefore agree. The last round uses the preceding paragraph. Starting from the empty match and iterating $D$ a total of $r$ times gives (i).

For (ii) work at the outermost stage. After removing a pebble pair retain the complete triangle of each tip still occupied and the centers still occupied, forgetting everything else. One new vertex brings in at most one further center. At most $k$ centers are ever needed at a time, so no test can be completed. A fresh center can be matched arbitrarily and a new triangle copied by the extension scheme. This maintains the correspondence indefinitely.

To see the assertions about theories, axiomatize each deletion by requiring that the definably recovered graph satisfy the triangle axioms with the given center theory and that deleting its partner edges give back the input. Lemma~\ref{graphlemma}(i),(iii) applies at each stage. On completions the forward map is computable by proof search and the inverse by interpreting the centers. Taking the intersection over the compact parameter space gives a decidable theory with exactly these completions by the argument of Section~\ref{sec:graph}. Each step preserves the classwise correspondence. The centers form a definable infinite coinfinite set before and after deletion, so the injections of Section~\ref{sec:copies} give the joint Borel bijections.
\end{proof}

\end{document}